\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Realignment and descent for universes of sheaves},
  pdfauthor={Zhenyu Sun}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\Pow}{\mathcal P}
\newcommand{\calS}{\mathcal S}
\newcommand{\GSet}{G\text{-}\mathbf{Set}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\pt}{\mathsf{M}}
\newcommand{\res}{\mathbin{|}}
\newcommand{\smallp}{\mathsf{P}}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\ta}{\widetilde{\calS}}
\newcommand{\e}{\mathrm e}
\newcommand{\N}{\mathbb N}
\newcommand{\ka}{\kappa}

\title{Realignment and descent for universes of sheaves}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Realignment asks whether a classification of a small family on a
subobject of its base extends to the whole family with both arrows
unchanged on the boundary. We study the pointwise form of the
lifting question of Gratzer, Shulman and Sterling. In an elementary
topos, pullback stability, a generic map and descent suffice to
construct a realigning generic for the same class. The construction
labels fiber elements by predicates on subobjects. It gives a
constructive lifting theorem for universes satisfying (U1)--(U7)
on small internal sites, including cumulative hierarchies.
Working in ZFC with a strongly inaccessible cardinal~$\ka$, we give
a counterexample without descent. A universe satisfying (U1)--(U6)
and (U8) induces a pointwise class on a convergent sequence that has
a generic map but no realigning generic. For the corresponding
universes in $G$-sets with $|G|<\ka$, a fixed point criterion
characterizes realignment on each small site. It holds on every such
site exactly when $G$ is finitely generated.
\end{abstract}

\tableofcontents

\section{Realignment for a prescribed class}\label{intro}

A generic map classifies each small family by a pullback square.
Suppose a classification is already given on part of the base.
Can one extend it to the whole base while preserving both arrows
of the given square? This extension property is called
\emph{realignment}. It allows choices of codes for type operations
to agree strictly across a hierarchy of universes.

Gratzer, Shulman and Sterling ask whether realignment lifts from a
base topos without choice to topoi bounded over it \cite[\S7.1]{GSS}.
We study the pointwise class on a specified internal site that is small at the
universe level in question. We allow the generic map to change and
keep the class of maps fixed. This distinction matters even over
sets. A particular sheafified generic may fail realignment
\cite[Lemma~2.3.5]{GSS} while another generic for the same class
succeeds. In our counterexample every generic map for the induced
class fails.

\paragraph{Axioms.}
Let $\E$ be an elementary topos and $\calS$ a class of maps, called
\emph{small maps}. An object is small if its terminal map is small.
A cartesian morphism $p\to q$ is a pullback square with vertical
arrows $p$ and $q$. We use the numbering of
\cite[Definitions~1.1.2 and~1.1.4, Remark~1.1.6]{GSS}, following
Streicher's notion of universe \cite{Str}.
\begin{enumerate}[label=(U\arabic*),leftmargin=3.6em,itemsep=2pt,parsep=0pt]
\item $\calS$ is stable under pullback.
\item Every monomorphism belongs to $\calS$.
\item $\calS$ is closed under composition.
\item For $Z\xrightarrow{g}X\xrightarrow{f}B$ with $f,g\in\calS$,
the dependent product $\Pi_f(g)$ is small over $B$.
\item There is a \emph{generic map} $q:E\to V$ in $\calS$ receiving
a cartesian morphism from every $p\in\calS$.
\item The subobject classifier $\Omega$ is small.
\item If $e:B'\onto B$ is epic and $e^*p$ is small, then $p$ is small
\emph{(descent)}.
\item For every mono $i:A\into B$ and every small $p:X\to B$, each
cartesian morphism $i^*p\to q$ extends to a cartesian morphism
$p\to q$ \emph{(realignment)}.
\end{enumerate}

In (U5) the square must exist globally. In (U8) both arrows of its
restriction must equal the prescribed arrows. Without (U7), a map
that admits a classification after epimorphic base change may have
no global classification. Proposition~\ref{base} gives an example.

\paragraph{Pointwise smallness.}
For an internal site $(\C,J)$ write $\F=\Sh_{\E}(\C,J)$. We say
the site is $\calS$-small if its object of objects $\C_0$ and
object of arrows $\C_1$ are small. A sheaf map $p:X\to B$ belongs
to the \emph{pointwise class} $\ta$ if the single arrow
\begin{equation}\label{total}
       \sum_{c\in\C_0}X(c)\ \longrightarrow\ \sum_{c\in\C_0}B(c)
\end{equation}
belongs to $\calS$ in $\E$. We use the same convention for presheaves.
This is the pointwise definition of \cite[\S4]{vdBM} and the internal
analogue of \cite[Definitions~2.2.1 and~2.3.1]{GSS}.

To see the relation with testing on representables, work with the
underlying presheaves. For $b\in B(c)$ the pullback to the representable
$yc$ has component at $d$ given by
\[
                   \sum_{f:d\to c}X(d)_{b|f}.
\]
Here $b|f$ denotes restriction along~$f$. If \eqref{total} is small,
these sums are small over the parameters $(c,b,d)$ by the site bound
and (U1)--(U3). Conversely, restricting to $d=c$ and taking the
subobject indexed by $1_c$ recovers the family of fibers of
\eqref{total}. This argument tests the whole parameterized family
and requires no supply of global points.

\begin{thm}[Pointwise lifting]\label{main}
The following statements hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In ZFC with a strongly inaccessible cardinal, there is a
Boolean elementary topos in which some epimorphism does not split,
a class satisfying (U1)--(U6) and (U8), and a small internal site
with countably many objects and arrows on which $\ta$ satisfies
(U1)--(U6) but no generic map for $\ta$ satisfies (U8).
\item In any elementary topos, (U1)--(U7) suffice for the existence
of a generic map satisfying (U8) for the same class. On every small
internal site over this base, $\ta$ satisfies (U1)--(U8) with a
suitable generic map. Both assertions in this item have intuitionistic
proofs without choice.
\end{enumerate}
\end{thm}

The counterexample in Section~\ref{negative} uses a group action.
Each group element fixes the same section on a sufficiently late tail
of a convergent sequence, but no tail works for the whole group.
A prescribed boundary on the isolated points forces the classifying code
to be fixed by the whole group, although a stabilizer still acts
nontrivially on a fiber. Theorem~\ref{criterionthm} supplies the generic
map needed for (U5) and identifies exactly when this obstruction
vanishes. Theorem~\ref{all} relates the criterion to finite generation,
and Corollary~\ref{pspace} characterizes the relevant $T_1$ spaces
for countably generated groups that are not finitely generated.

For the positive result, Section~\ref{labels} constructs a new generic
map using only (U1), (U5) and (U7). The key is a predicate that
extends a label across an arbitrary boundary while preserving
injectivity on each fiber. Section~\ref{transfer} first transfers
descent and genericity to sheaves and then applies this construction.
Corollary~\ref{cum} treats cumulative universes. The transfer theorem
assumes a small site at the chosen level. Without a size bound,
sheafification can fail to preserve pointwise smallness
(Lemma~\ref{plus} and the example following it).

\section{A counterexample on a convergent sequence}\label{negative}

\subsection{Small maps of \texorpdfstring{$G$}{G}-sets}

Work in ZFC with a strongly inaccessible cardinal~$\ka$. Let~$G$ be a
discrete group of cardinality less than~$\ka$, acting on the left.
The topos~$\GSet$ is Boolean, since the complement of an invariant
subset is invariant. For $G\ne 1$ the regular action gives an epimorphism
$G\to 1$ with no equivariant section. The distinction between a global
section and internal existence matters here. Internally, choice holds
in this example. Indeed, the underlying set of the object of sections of
an equivariant surjection consists of all set-theoretic sections, with
the conjugation action. It is inhabited by external choice, but it need
not have a fixed point.

\begin{defn}\label{class}
A map $p:X\to B$ of $G$-sets belongs to $\calS_G$ if
\begin{equation}\label{SG}
 |X_b|<\ka\quad(b\in B),\qquad
 b\in B^G\ \Longrightarrow\ X_b\subseteq X^G .
\end{equation}
Over a point with proper stabilizer the stabilizer may act arbitrarily
on the fiber. The fixed point condition uses the whole of $G$.
\end{defn}

\begin{prop}[The base universe]\label{base}
The class $\calS_G$ satisfies (U1)--(U6) and (U8). When $G\ne 1$ it
fails (U7).
\end{prop}
\begin{proof}
An equivariant map sends fixed points to fixed points, so
\eqref{SG} is stable under pullback.
A monomorphism has at most one element in each fiber, so the stabilizer
of the base point fixes that fiber pointwise. For composable small maps
$Z\to X\to B$ and $b\in B^G$, every $x\in X_b$ is fixed, as is every
element of $Z_x$. Consequently $G$ acts trivially on both the sum and
the product of the $Z_x$ over $x\in X_b$. Strong inaccessibility gives
the cardinal bounds over arbitrary $b$. Finally, the subobject
classifier is the trivial two-element $G$-set.

For a generic map take the disjoint union of the maps
\[
             G\times_H D\longrightarrow G/H
\]
indexed by subgroups $H\leq G$ and actions of $H$ on ordinals
$D<\ka$, using only trivial actions if $H=G$. This map belongs to
$\calS_G$. Given $p$ as in \eqref{SG}, choose one representative of
each base orbit and identify its fiber with such an $H$-set for the
stabilizer $H$. Transport on the orbit gives the required cartesian
morphism. These choices are external choices for constructing the model.
To realign a classification, keep the given square on the boundary
and classify the restriction to its invariant complement. The two
squares assemble to a pullback square over the whole base
\cite[Remark~2.1.3]{GSS}. Finally, for $G\ne 1$ the map $G\to 1$ fails
\eqref{SG}, whereas its pullback $G\times G\to G$ satisfies it because
the base has no fixed points. Thus (U7) fails. The regular action is
locally classified by the generic map, but it has no global
classification. An internal existential quantifier for a code would
therefore change the class under consideration.
\end{proof}

\subsection{A boundary with no extension}

Take
\[
                 G=\bigoplus_{m\in\N} C_2,\qquad \N=\{0,1,\ldots\}.
\]
Write $e_m$ for the generator in position $m$. On the space
$\N\cup\{\infty\}$ of a convergent sequence take the basis
\[
        D_m=\{m\},\qquad T_n=\{\infty\}\cup\{m\in\N:m\geq n\}.
\]
The site consists of inclusions with the ordinary covering topology.
Every covering sieve on $T_n$ contains a disjoint cover by $T_N$ and
the $D_m$ for $n\leq m<N$, for some $N\geq n$. Give this site the
trivial $G$-action. The objects and arrows form countable sets,
and even the set of covering sieves has cardinality less than~$\ka$.
Hence the site is $\calS_G$-small.

An internal presheaf on a trivial-action site is an ordinary presheaf
with a natural $G$-action. The forgetful functor to sets preserves limits
and exponentials and reflects isomorphisms. In particular, the underlying
matching families are all the ordinary matching families. The sheaf
condition therefore identifies internal sheaves with $G$-objects in the
ordinary sheaf topos. Since the action preserves each stage,
\eqref{total} amounts to \eqref{SG} at each basic open.

Define two equivariant sheaves by
\[
\begin{array}{c|cc}
    &D_m&T_n\\ \hline
 Y & 2 & \prod_{j\geq n}2\\[2pt]
 Z & 1 & K
\end{array}
\qquad K=\{0,1\},\quad g\cdot k=k+g_0\pmod 2 .
\]
Here $2=\{0,1\}$. The element $g=(g_j)$ adds $g_j$ modulo two in
coordinate~$j$ of $Y$, both on $D_j$ and on any tail containing it.
Restrictions in $Y$ are projections. The restrictions of $Z$ between
tails are identities, and those to isolated points are unique. For
each disjoint cover above, gluing amounts to decomposing a product in
$Y$ and retaining the value on the covering tail in $Z$. Thus both
presheaves are sheaves. Let $A\into Y$ be the subobject supported on
the open~$\N$. Explicitly, $A(D_m)=Y(D_m)$
and $A(T_n)=\varnothing$. Consider
\begin{equation}\label{p}
                   p:Y\times Z\longrightarrow Y .
\end{equation}
No section of~$Y$ on a basic open is fixed by all of~$G$, since a
generator flips any specified coordinate. Thus $p$ is pointwise small,
and its pullback to~$A$ is an isomorphism.

\begin{prop}[An obstruction for every target]\label{obstruction}
No pointwise small map $r:F\to W$ receives a cartesian morphism
from \eqref{p} whose base map on $A$ is the restriction of a constant map
$Y\to 1\to W$.
\end{prop}
\begin{proof}
Suppose the base map of such a square is $c:Y\to W$. Let $y\in Y(T_0)$
be the zero sequence and put $w=c(y)$. Fix $g\in G$ and take $N$ larger
than every index in its support. Since $gy$ and $y$ agree on $T_N$,
equivariance gives $gw=w$ there. On each $D_m$ the constant boundary
value comes from an equivariant map $1\to W$ and is therefore fixed.
Separatedness gives $gw=w$ on $T_0$. Although $N$ depends on $g$, the
conclusion holds for every $g$. In particular $w\res T_1$ is $G$-fixed.

Now $e_0$ fixes $y\res T_1$ but interchanges the two elements of the
fiber $K$ over it. The cartesian square gives a bijection
\[
                 K\xrightarrow{\ \cong\ }F(T_1)_{w\res T_1}
\]
equivariant for the stabilizer of $y\res T_1$, in particular for
$e_0$. By \eqref{SG} the right hand side is pointwise fixed by $G$.
This is impossible.
\end{proof}

\begin{cor}\label{nogeneric}
No generic map for the pointwise class in this example satisfies (U8).
\end{cor}
\begin{proof}
Classify $1\to 1$ by the candidate generic map and pull this square back
to $A$. Use the isomorphism $p\res A\cong\id_A$ to specify the whole
boundary square. An extension contradicts Proposition~\ref{obstruction}.
\end{proof}

Theorem~\ref{criterionthm} will supply a generic map for this class.
Thus the obstruction separates (U8) from (U5).

\subsection{Presheaf classification and sheafification}

The obstruction in Proposition~\ref{obstruction} arises when we pass
from presheaves to sheaves. We first describe the presheaf generic
over an arbitrary elementary topos.

\begin{lem}[Presheaf classification]\label{presheaf}
Let $q:E\to V$ be generic for a pullback-stable class~$\calS$ in
an elementary topos. On an internal category~$\C$, the pointwise
presheaf class has a generic map~$\wh q$. If $q$ satisfies (U8),
so does~$\wh q$.
\end{lem}
\begin{proof}
Use the Hofmann--Streicher construction
\cite{HS} in the form of \cite[\S2.2]{GSS}. A code at $c$ specifies $v_f\in V$ for every
$f:d\to c$ and a function $\sigma_{f,u}:E_{v_f}\to E_{v_{fu}}$
for every $u:e\to d$. Require
$\sigma_{f,1_d}=\id$ and
$\sigma_{fu,w}\sigma_{f,u}=\sigma_{f,uw}$.
Restriction along~$f$ gives the code $(v',\sigma')$ with
$v'_u=v_{fu}$ and $\sigma'_{u,w}=\sigma_{fu,w}$.
The total presheaf adds an element of $E_{v_{1_c}}$, restricted
along~$f$ by $\sigma_{1_c,f}$. Evaluation at identity arrows exhibits
the total component map of~$\wh q$ as a pullback of~$q$.

Given a pointwise small $p:X\to B$, classify the single arrow
\eqref{total} by $q$. This gives codes $v(d,b')$ and bijections
$\tau_{d,b'}:X(d)_{b'}\to E_{v(d,b')}$, uniformly in $(d,b')$.
At $b\in B(c)$ set
\[
 v_f=v(d,b|f),\qquad
 \sigma_{f,u}=\tau_{e,b|fu}\,X(u)\,\tau_{d,b|f}^{-1},
\]
where $X(u)$ acts on the indicated fibers. The presheaf laws give
the two required identities and naturality. The maps $\tau_{c,b}$
give the top arrow of the classifying square.

Now suppose a square is prescribed on a subpresheaf $A\into B$.
Its identity components give a square into~$q$ on the corresponding
subobject of the base of~\eqref{total}. Use (U8) for~$q$ to extend
that square, then apply the preceding construction. On $A$,
naturality of the old base map recovers $v_f$ from the identity
component at $b|f$. Naturality of the old top map forces the
restriction functions of the prescribed code to equal the displayed
conjugates. Thus both
arrows of the classification agree on the boundary.
\end{proof}

\begin{cor}[Sheafification without descent]\label{hs}
On the site of Section~\ref{negative}, the pointwise presheaf class
induced by $\calS_G$ for $G=\bigoplus_{m\in\N}C_2$ has a realigning
generic. The sheafification of every such generic fails to be
pointwise small.
\end{cor}
\begin{proof}
The first assertion follows from Proposition~\ref{base} and
Lemma~\ref{presheaf}. Regard the map~\eqref{p} and the mono
$A\into Y$ as presheaf maps. Apply (U8) in presheaves with the
constant boundary obtained by classifying $1\to 1$. Left exact sheafification
takes the resulting square to a cartesian square with constant boundary
in sheaves. The asserted failure follows from Proposition~\ref{obstruction}.
\end{proof}

Thus the sheafification step in the construction discussed in
\cite[\S7.1]{GSS} can fail to preserve smallness. The pointwise
sheaf class still has a generic map, as we show in
Theorem~\ref{criterionthm}.

\section{Extending labels by pointed predicates}\label{labels}

We now work intuitionistically in an arbitrary elementary topos.
A classification by membership amounts to labeling the elements of
each fiber injectively. To extend a prescribed labeling, we need a way
to separate new labels without deciding whether a point lies on the
boundary. For an object~$L$ we use predicates on its subobjects that
hold of the full subobject. Put
\[
  \pt(L)=\{P\in\Pow(\Pow L)\mid L\in P\}.
\]
Here $L$ inside a membership formula denotes the full subobject of $L$.
We write $P(T)$ for $T\in P$.

\begin{lem}[Extension with control of equality]\label{extension}
Let $D\into X$, $r:X\to L$ and $a:D\to\pt(L)$ be given. There is an
extension $b:X\to\pt(L)$ of $a$ such that internally
\[
 \bigl((x\in D\leftrightarrow x'\in D)\ \wedge\ b(x)=b(x')\bigr)
 \ \Longrightarrow\ x\in D\ \vee\ r(x)=r(x').
\]
In particular, let $p:X\to B$, $A\into B$ and $D=X\times_B A$.
If $a$ is injective on the fibers of $D\to A$ and $r$ is injective on
the fibers of $p$, then $b$ is injective on the fibers of $p$.
The construction commutes with isomorphisms of the input data.
\end{lem}
\begin{proof}
Write $\phi_x$ for $x\in D$. In the context $h:\phi_x$, write $a(x,h)$
for the prescribed value. Define
\begin{equation}\label{formula}
 b(x)(T)\quad\Longleftrightarrow\quad
       \bigl(\forall h:\phi_x\ \ a(x,h)(T)\bigr)
             \ \wedge\ \bigl(\phi_x\vee r(x)\in T\bigr).
\end{equation}
For $T=L$ both conjuncts hold. Under $\phi_x$ the first conjunct
reduces to the prescribed predicate and the second is true. This
proves equality on the boundary.

To distinguish two labels, test the first at
\[
                T_x=\{z\in L\mid \phi_x\vee z=r(x)\}.
\]
Under $\phi_x$ this is all of $L$, so the first conjunct of
\eqref{formula} holds at $T_x$ without any assumption. The second holds
since $r(x)\in T_x$. Thus $b(x)(T_x)$ holds. If $b(x)=b(x')$, testing
$b(x')$ at $T_x$ gives
$\phi_{x'}\vee\phi_x\vee r(x')=r(x)$. This proves the implication.
If $p(x)=p(x')$, the boundary propositions are equivalent. In the
first case both points lie on the boundary and injectivity of $a$
gives $x=x'$. In the second case injectivity of $r$ does so.
Transporting subobjects along an isomorphism of $L$ preserves
\eqref{formula}, giving the asserted invariance. No step decides
$\phi_x$.
\end{proof}

The next lemma isolates the use of descent in the construction of
objects of small subobjects, following Streicher's definability
argument \cite[\S4]{Str}. We make no size assumption on the
classifying object itself.

\begin{lem}[Small subobjects]\label{smallpower}
Suppose $\calS$ has (U1), (U5) and (U7), with generic $q:E\to V$.
For every object~$M$ there is a subobject
$\smallp_{\calS} M\into\Pow M$ with the following property.
A map $B\to\Pow M$ factors through $\smallp_{\calS} M$ if and only
if the corresponding subobject of $B\times M$ is small over~$B$.
\end{lem}
\begin{proof}
Form the object of pairs $(v,m)$ with $v\in V$ and $m:E_v\into M$.
Send $(v,m)$ to the image of $m$ in $\Pow M$ and let
$\smallp_{\calS} M$ be the image of this assignment. Pulling the
membership family back along the epimorphism from pairs to their
image gives, via $m$, the pullback of~$q$. By (U1) and (U7) the
membership family is small, so every pullback of it is small.

Conversely, let $D\into B\times M$ be small over $B$. By (U5), a
single classification of $D\to B$ gives codes $v(b)$ and isomorphisms
$E_{v(b)}\cong D_b$ over $B$. Composing with $D_b\into M$ gives a map
from $B$ to the object of pairs. Its composite into $\Pow M$ classifies
$D$, so this classifier factors through the image. The factorization
is unique and stable under pullback because the inclusion is monic.
\end{proof}

\begin{thm}[Replacement of the generic map]\label{replacement}
Let $\calS$ have (U1), (U5) and (U7), with generic $q:E\to V$.
Let $j:E\to L$ be injective on each $q$-fiber, for instance
$j=\id_E$. Put $M=\pt(L)$. Then the membership map
\[
 \pi:\{(P,s)\in M\times\smallp_{\calS} M\mid P\in s\}
               \longrightarrow \smallp_{\calS} M
\]
is generic for exactly $\calS$ and satisfies (U8).
\end{thm}
\begin{proof}
By Lemma~\ref{smallpower}, $\pi$ is small. A cartesian map from
$p:X\to B$ to $\pi$ gives a map $\ell:X\to M$ with
$(p,\ell):X\into B\times M$ monic. Conversely, for $p$ small, every
such $\ell$ yields a cartesian map. Its base component sends $b$ to
the image of its fiber, and its total component sends $x$ to the pair
of $\ell(x)$ and the code of its fiber. These assignments are
inverse to each other on the two arrows of the square.

For a given small~$p$, (U5) provides a cartesian map $p\to q$.
Composing its top arrow with~$j$ gives $r:X\to L$ injective on
fibers. A prescribed boundary square over $A\into B$ gives labels on
$D=X\times_B A$. Lemma~\ref{extension} extends them to labels on $X$
that remain injective on fibers. The extended labels classify $p$.
Since images commute with pullback, the two image subobjects on $A$
agree. Their maps to $\smallp_{\calS}M$ are therefore equal as arrows.
The description by pairs gives equality of the top arrows as well.
Taking the empty boundary proves genericity, and (U1) implies that
every map classified by $\pi$ belongs to~$\calS$.
\end{proof}

The proof needs the object of small subobjects only for $M=\pt(L)$.
If it
is given with the property in Lemma~\ref{smallpower}, the replacement
works under (U1) and (U5) alone. In particular, extending labels does
not require a choice of representatives of isomorphism classes.

\section{Transfer over a small internal site}\label{transfer}

Throughout this section $\calS$ satisfies (U1)--(U7) in~$\E$.
We first transfer descent and construct a generic map in sheaves.
Theorem~\ref{replacement} will then give realignment. We reason
internally in~$\E$, interpreting each smallness claim for the
entire family over its parameter object.

\subsection{Small families and sheafification}

By (U1)--(U4), small families are closed under subobjects,
dependent sums and dependent products. For $f:X\to B$ small,
the slice power object
\[
             \Pow_B X=\Pi_f(X\times\Omega\to X)
\]
is small over~$B$ by (U1), (U4) and (U6). If $e:X\onto Y$ is an
epimorphism over~$B$, the map $Y\to\Pow_B X$ sending $y$ to
$e^{-1}(y)$ is monic. Indeed each $y$ locally has a preimage, and
equality of the two fibers forces equality of their indices.
Thus quotients of small families over the same base are small.

Write $\wh\C$ for the internal presheaf topos and
$a:\wh\C\rightleftarrows\F:i$ for sheafification and inclusion.
We recall why the usual construction of $a$ works without choice.
A section of $P^+$ is the class of a matching family on a covering
sieve. Two representatives are equivalent if the sieve in their
intersection on which they agree is covering. Local character of the
topology applied to this sieve shows that $P^+$ is separated.
A class is locally in the image of the unit $\eta:P\to P^+$,
as witnessed by any representative.

If $P$ is separated, $\eta$ is monic. Given a matching family
$(s_f)_{f\in R}$ in $P^+$, the arrows $f\in R$ for which $s_f$
lies in the image of $\eta$ form a covering sieve by local character.
There the lifts are unique, hence matching. Their class glues the
given family by separatedness of $P^+$. Thus $P^{++}$ is a sheaf.
Maps into a sheaf extend uniquely across each unit by gluing.
Common covering refinements compute binary products of classes,
and restriction to the sieve of equality computes equalizers.
The terminal presheaf is unchanged, so $aP=P^{++}$ is left exact.

\begin{lem}[Closure and descent]\label{siteaxioms}
For a small internal site, $\ta$ satisfies (U1)--(U4), (U6) and (U7).
\end{lem}
\begin{proof}
Pullbacks, monomorphisms and composition are computed on components.
For pointwise small $Z\to X\xrightarrow{f}B$, the dependent product
at $(c,b)$ consists of the compatible elements of
\[
     \prod_{u:d\to c}\ \prod_{x\in X(d)_{b|u}} Z(d)_x .
\]
The indexing arrows form a small family by the site bound, and the
remaining families are small by hypothesis. Compatibility cuts out a
subobject. This presheaf formula computes the sheaf dependent product
because, for each presheaf $T$ over $iB$, adjunction and left exactness
give natural bijections
\[
\begin{aligned}
 \operatorname{Hom}_{\wh\C/iB}(T,i\Pi_f Z)
 &\cong \operatorname{Hom}_{\F/X}(aT\times_B X,Z)\\
 &\cong \operatorname{Hom}_{\wh\C/iX}(T\times_{iB}iX,iZ).
\end{aligned}
\]
Closed sieves form a subobject of the power object of the family of
arrows into $c$, giving (U6).

For (U7), let $e:B'\onto B$ be a sheaf epimorphism and assume that
$e^*p$ is pointwise small for $p:X\to B$. The sections of $B$ locally
in the image of $e$ form a subsheaf by transitivity of covering.
Since $e$ factors through it, this subsheaf is all of $B$.
Consequently the following sieve covers $c$ for each $b\in B(c)$.
\[
    R_b=\{f:d\to c\mid \exists b'\in B'(d)\ (e b'=b|f)\}.
\]
The object of quadruples $(c,b,f,b')$ with $e b'=b|f$ maps
epimorphically in $\E$ to the triples $(c,b,f)$ with $f\in R_b$.
The family $X(d)_{b|f}$ over these triples is small after that base
change by the hypothesis on $e^*p$. It is therefore small by (U7)
in~$\E$. Separatedness gives a monomorphism
\[
        X(c)_b\ \into\ \prod_{(f:d\to c)\in R_b} X(d)_{b|f}.
\]
The indexing sieve is small uniformly in $(c,b)$, so (U2)--(U4) give
smallness of the entire map \eqref{total}. No simultaneous choice of
the lifts $b'$ was made.
\end{proof}

\begin{lem}[Smallness under sheafification]\label{plus}
On an $\calS$-small internal site, sheafification takes each
pointwise small presheaf map $P\to Q$ to a pointwise small
sheaf map $aP\to aQ$.
\end{lem}
\begin{proof}
We adapt the plus-construction argument of van den Berg and
Moerdijk \cite[Proposition~4.4]{vdBM}, also given in
\cite[Proposition~5.4.4]{vdB}. Keep the representatives
$(c,R,\beta)$ of sections $[R,\beta]\in Q^+(c)$ as parameters.
Here $R$ is a covering sieve and $\beta$ is a matching family.
Over these parameters the following family maps epimorphically
onto the fiber of $P^+(c)\to Q^+(c)$ at $[R,\beta]$.
\[
   \sum_{\substack{T\subseteq R\\ T\in J(c)}}
   \left\{(x_f)_{f\in T}\in\prod_{(f:d\to c)\in T}
          P(d)_{\beta_f}\ \middle|\ (x_f)\text{ is matching}\right\}.
\]
The map sends $(T,x)$ to $[T,x]$. For any element of the indicated
fiber, a representative exists locally in~$\E$. Its image agrees
with $\beta$ on a common covering refinement in $J(c)$. Restriction
to that refinement proves local surjectivity. The indexing sieves form a small family by the power
object bound, and matching is a subobject condition on a small
product. Thus the displayed sum is small over the representatives.
Quotient closure gives the same bound for its image. The map from
representatives to classes is epic, so (U7) in~$\E$ gives smallness
over all classes. Applying this argument twice proves the lemma.
\end{proof}

Lemma~\ref{plus} can fail without a size bound on the site. In ZFC, fix
a strongly inaccessible cardinal $\ka$ and take small maps in sets
to be those with fibers of size less than~$\ka$. On a discrete
space of cardinality~$\ka$,
use the basis consisting of the singletons and the whole space.
The constant two-element presheaf is pointwise small. After
sheafification its global sections are all functions from the space
to a two-element set, of which there are $2^\ka$.

\subsection{The lifted universe}

\begin{thm}[Constructive transfer]\label{positive}
For any $\calS$-small internal site, the pointwise class~$\ta$
satisfies (U1)--(U7) and has a generic map satisfying (U8).
The construction uses neither choice nor excluded middle.
\end{thm}
\begin{proof}
Apply Lemma~\ref{presheaf} to a generic map $q:E\to V$ in~$\E$.
By Lemma~\ref{plus}, $a\wh q$ is pointwise small.
A pointwise small sheaf map, regarded as a presheaf map, has a
cartesian classification by $\wh q$. Applying $a$ preserves the
pullback square, and the counit $ai\cong\id_{\F}$ identifies the
classified family with the original one. This proves (U5) in~$\F$.
Lemma~\ref{siteaxioms} supplies the remaining axioms through (U7).
Now apply Theorem~\ref{replacement} in~$\F$ with
$L=\operatorname{dom}(a\wh q)$. The resulting membership map
satisfies (U8), whether or not $a\wh q$ does. This completes
the proof of Theorem~\ref{main}(2).
\end{proof}

\subsection{Cumulative universes}

By a cartesian inclusion we mean a cartesian morphism whose
base map is monic. Its top map is then monic as well. For the
externally indexed hierarchy below, we take the structural operations
of the topos, including pullbacks and power objects, as given.

\begin{cor}[Cumulative levels]\label{cum}
Let $(\calS_n,q_n)_{n\in\N}$ be an externally indexed hierarchy in
$\E$ with nested classes satisfying (U1)--(U7). Suppose that the
generic maps have compatible cartesian inclusions and that the base
of $q_n$ is $\calS_{n+1}$-small. If the site is $\calS_0$-small, then
the pointwise classes admit realigning generics with compatible
cartesian inclusions and the same next-level size bound.
\end{cor}
\begin{proof}
In Lemma~\ref{presheaf},
embed each component code and transport its restriction functions
along the fiber isomorphisms of the given cartesian inclusion.
The original code and functions are recovered on the image, so
this is monic on codes. Evaluation at identity arrows shows that
the square on total objects is cartesian. These inclusions compose,
and sheafification preserves them. Write $L_n$ for the domain of
$a\wh q_n$.

Both objects of $\wh q_n$ are pointwise small at level $n+1$.
Indeed the arrows and codes are small there, the decoded families
are small by nesting, and the functor laws cut out a subobject of
a family built by small sums and products. Lemma~\ref{plus} applied
to the maps to the terminal presheaf preserves this bound.

For a mono $j:L\into L'$ the map
\[
     \pt(j)(P)(T')=P(j^{-1}T')
\]
is monic because each subobject of $L$ is the inverse image of
its direct image. These maps compose. Apply this to $L_n\into L_{n+1}$
and write $m:\pt(L_n)\into\pt(L_{n+1})$ for the induced mono.
For a family of small subsets $s$, its direct image $m_!s$ is
isomorphic to $s$ over the parameter object and is small at the next
level by nesting. Since $m^*m_!s=s$, the resulting map on objects
classifying small subobjects is monic. The same fiber isomorphism makes the
membership square cartesian. Direct images compose, so these
inclusions are compatible. Finally, $\pt(L_n)$ is small at level $n+1$ by closure under
power objects and subobjects. The same holds for
$\smallp_{\widetilde{\calS}_n}\pt(L_n)$, a subobject of
$\Pow(\pt(L_n))$.
\end{proof}

\paragraph{Strict choices of operations.}
We first choose compatible codes for dependent products and sums
over any finite interval of levels. For the full sequence we give
a sufficient condition. Write $\pi_n:D_n\to U_n$ for the new generics and $i_n$ for
the cartesian inclusions. For dependent products put
\[
    B_n=\sum_{u\in U_n} U_n^{(D_n)_u},\qquad
    (Q_n)_{(u,v)}=\prod_{z\in (D_n)_u}(D_n)_{v(z)} .
\]
The maps $Q_n\to B_n$ are small by (U1) and (U4), since both
the indexing and the indexed families are pullbacks of $\pi_n$.
Write $j:U_n\into U_{n+1}$ for the base of $i_n$ and
$h_u:(D_n)_u\cong (D_{n+1})_{ju}$ for its fiber isomorphisms.
The induced map $B_n\into B_{n+1}$ sends $(u,v)$ to
$(ju,j\circ v\circ h_u^{-1})$. It is monic since $j$ is monic and
$h_u$ is invertible. The product comparison sends a section $s$
to the section with value $h_{v(z)}(s(z))$ at $h_u(z)$. This is
a fiberwise isomorphism, so the comparison square is cartesian.
Given a cartesian classification at level $n$, compose
it with $i_n$ and use this comparison to prescribe the whole boundary
square at level $n+1$. Axiom (U8) gives a classification at the higher level with
strict agreement, as in \cite[\S1.2]{GSS}. Replacing the product in
$Q_n$ by a sum gives the same argument using (U3).

This proves compatibility for any finite list of successive levels.
For an external sequence of operations, suppose ambient classifications
of the operation families into $a\wh q_n$ are supplied at all levels.
Their top maps give the required fiberwise injections into $L_n$
directly. Formula~\eqref{formula} then implements the successive
extensions by recursion with no further choices. A classification
into $\pi_n$ alone gives labels in $\pt(L_n)$. We do not infer an
infinite sequence of ambient witnesses from their separate existence.

\section{An exact criterion for equivariant sheaves}\label{criterion}

Return to ZFC with $\ka$, $G$ and $\calS_G$ as in
Definition~\ref{class}. Let $(\C,J)$ be an ordinary site with fewer
than $\ka$ objects and arrows, and put $\A=\Sh(\C,J)$. We write
$\A^G$ for the category of $G$-objects in~$\A$. As in
Section~\ref{negative}, this is the topos of internal sheaves for the
corresponding trivial-action site in~$\GSet$. We do not assume that the
site is subcanonical. For $Y\in\A^G$ put
\[
          E_g(Y)=\Eq(g,\id_Y),\qquad Y^G=\bigcap_{g\in G}E_g(Y).
\]
All these equalizers and intersections are taken in $\A$ after forgetting
the action. Individual $E_g(Y)$ need not be invariant. For an invariant
subobject $A\into Y$ we consider the following equality in $\Sub_\A(Y)$.
\begin{equation}\label{fixedlaw}
 \boxed{\displaystyle
    \bigcap_{g\in G}\bigl(A\vee E_g(Y)\bigr)
                    = A\vee Y^G .}
\end{equation}
Joins are computed in the ordinary sheaf topos. For a section on the
left, each $g$ admits a cover on which the section locally lies in $A$
or is fixed by $g$. On the right a single cover must work for the
entire group.

\begin{thm}[Fixed point criterion]\label{criterionthm}
The pointwise class induced by $\calS_G$ in $\A^G$ satisfies
(U1)--(U6). It admits a generic map satisfying (U8) if and only if
\eqref{fixedlaw} holds for every $Y\in\A^G$ and every invariant
$A\into Y$.
\end{thm}

We prove necessity by collapsing a regular $G$-orbit over
$A\vee Y^G$. For the converse we build a generic whose codes record
both a subset and a separate marker for its base section. The marker
lets us control which codes become fixed during an extension.

\subsection{Closure and the necessity of the criterion}

Axioms (U1)--(U3) follow on components. The dependent product has the
compatible-section description of Lemma~\ref{siteaxioms}, here with
the natural action on functions. At a fixed base section all of its
restrictions are fixed, hence all the arguments and all the values
of the section are fixed by \eqref{SG}. The cardinal bound follows
from inaccessibility. The subobject classifier has trivial $G$-action
and at each stage is a collection of sieves on a set of size less than
$\ka$. This proves (U4) and (U6).

We need a cardinal bound in the ordinary sheaf topos. If
$|Q(c)|<\ka$ for every $c$, then $|(\Pow Q)(c)|<\ka$ for every~$c$.
Indeed, $(\Pow Q)(c)$ classifies subobjects of $a(yc)\times Q$,
where $yc$ is the representable presheaf. Each application of plus
preserves component sizes below~$\ka$. There are fewer than~$\ka$
sieves at each stage, and each matching family has fewer than~$\ka$
entries, each in a set of cardinality less than~$\ka$. Thus the
disjoint union of the components of $a(yc)\times Q$ has size less
than~$\ka$, and so does its power set. Every subobject is determined
by a subset of this union. For a $G$-sheaf the underlying power object
is the ordinary one with its induced action on subobjects, by the
exponential adjunction with conjugation on maps.

\paragraph{Necessity.}

Assume that $q:D\to W$ is a pointwise small generic satisfying
(U8). The case of the trivial group is immediate. Put $I=A\vee Y^G$, which is invariant, and
$H=\bigcap_g(A\vee E_g(Y))$. The inclusion $I\leq H$ always holds.
Let $\Delta G$ be the constant sheaf with the left regular action.
For each $h\in G$ denote the corresponding constant section by
$\bar h$. Form the image of the equivariant map
\begin{equation}\label{collapse}
\begin{aligned}
 Y\times\Delta G&\longrightarrow Y\times\Pow(\Delta G),\\
 (y,h)&\longmapsto
       (y,\{k\in\Delta G\mid k=h\ \vee\ y\in I\}).
\end{aligned}
\end{equation}
Write $p:X\to Y$ for the projection of the image. The constant
sheaf $\Delta G$ has component sizes below~$\ka$ by the plus
construction. The power object bound therefore applies to the
fibers of $p$. Over $I$ all labels become full and $\Delta G$ is
inhabited, so $p$ restricts to an isomorphism there. In particular,
each fixed section has a fixed singleton fiber. Thus $p$ is
pointwise small.

Prescribe over $A$ the pullback of a classification of $1\to1$ and
extend by (U8). Write $c:Y\to W$ for the resulting code map. For each
$g$, the maps $c$ and $gc$ agree on $A$ and on $E_g(Y)$ by constancy
and equivariance, respectively. Consequently $c$ sends $H$ into $W^G$.

For $h\in G$, let $\lambda_h:Y\to X$ be the section of $p$ in
$\A$ obtained from $\bar h$ in~\eqref{collapse}. Fix $g\ne\e$.
In $\A$ we have
\[
                     \Eq(\lambda_\e,\lambda_g)=I .
\]
Indeed, equality of the labels evaluated at $k=\bar\e$ implies
$\bar\e=\bar g$ or $y\in I$. The equalizer of the two constant
sections is initial because the constant sheaf functor preserves
finite limits and the initial object. Conversely both labels are full on~$I$.

On $H\cap E_g(Y)$, the element $g$ fixes $y$ and carries
$\lambda_\e(y)$ to $\lambda_g(y)$. Its action on the generic fiber
over $c(y)$ is trivial, since $c(y)$ is fixed by all of~$G$.
Equivariance and fiberwise injectivity of the top arrow of the
classification give $\lambda_\e(y)=\lambda_g(y)$. This holds on
all site sections, which jointly detect subobjects. Consequently
$H\cap E_g(Y)\leq I$. Since $H\leq A\vee E_g(Y)$, finite
distributivity gives
\[
           H=(H\cap A)\vee(H\cap E_g(Y))\leq I .
\]

\subsection{Markers for sections and fibers}

\begin{lem}[Uniform markers]\label{markers}
There is a single $G$-sheaf $L$ with the following properties.
\begin{enumerate}
\item Every $G$-sheaf $Y$ admits an equivariant $r:Y\to L$ reflecting
stabilizers on all site sections. Thus $r(y)=r(gy)$ implies $y=gy$.
\item Every $p:X\to Y$ with component fibers of cardinality less than
$\ka$ admits an equivariant $s:X\to L$ monic on fibers over $Y$.
\end{enumerate}
\end{lem}
\begin{proof}
Use the $G$-set $K=\ka^G$ with $(gk)(h)=k(hg)$.
For each $Y(c)$ choose a function to $\ka$ that is injective on
each orbit, using $|G|<\ka$. For $X(c)$ in the second assertion
choose a function to $\ka$ injective on each fiber. These choices
use external choice. In either case a function $d$ gives the
equivariant map $x\mapsto(h\mapsto d(hx))$ into~$K$. Its identity
coordinate retains the required injectivity.

Define $R(c)=\prod_{f:d\to c} K$ with the diagonal $G$-action.
For $u:b\to c$ its restriction is $(R(u)z)_v=z_{uv}$ for $v:d\to b$.
The collection of chosen component maps gives a natural map into $R$ by evaluating them
on all restrictions. The identity coordinate detects stabilizers or
fiberwise equality. Take $L=aR$. For each $g$ the equalizer of the
first natural map with its translate is $E_g(Y)$ as an ordinary
presheaf. Left exact sheafification preserves this equalizer, hence
the stabilizer assertion. Similarly it preserves the monomorphism
into $Y\times R$ for the second assertion.
\end{proof}

\subsection{A generic map for every group}

Take $L$ as in Lemma~\ref{markers} and put $M=\pt(L)$. A candidate
code at $c$ is a pair $(t,S)\in (M\times\Pow M)(c)$, where $t$
is the marker. For $f:d\to c$ put
\[
 S[f]=\{x\in M(d)\mid d\Vdash x\in S|f\}.
\]
This means membership on the whole of stage $d$ in ordinary sheaf
semantics. In particular, $S$ can equally be regarded as a subobject
of $a(yc)\times M$. Impose the following conditions at every $f:d\to c$.
\begin{equation}\label{valid}
  |S[f]|<\ka,\qquad
         t|f\in M(d)^G\ \Longrightarrow\ S[f]\subseteq M(d)^G .
\end{equation}
For a candidate pair we test the marker alone, without assuming that
the pair is fixed. For a valid pair, a fixed marker forces the pair
to be fixed. Indeed, every $S[f]$ then consists of fixed elements,
and these sets determine $S$ by the sheafification adjunction applied
to $yc\times iM$, where $i$ denotes the inclusion of sheaves into
presheaves. Testing the marker alone lets us extend it independently
of the labels.

These pairs form an equivariant subsheaf $W$. Stability under
restriction and the action is immediate from translation of subsets.
If the conditions hold on a covering sieve $R$ of $c$, the map
\[
          S[f]\longrightarrow\prod_{u\in f^*R} S[fu]
\]
is injective by separatedness. The product gives the cardinal bound.
If the marker is fixed on $d$, its restrictions are fixed, so each
member is fixed on the cover and therefore on $d$. These are precisely
the locality checks for a subsheaf. Let
\[
 \rho:\{((t,S),x)\in W\times M\mid x\in S\}\longrightarrow W
\]
be the membership map. Its fiber at $(t,S)$ on stage $c$ is
$S[1_c]$. By \eqref{valid} this has size less than $\ka$ and
consists of fixed elements whenever $(t,S)$ is fixed.

For $p:X\to Y$ pointwise small, choose $r,s$ from Lemma~\ref{markers}.
The map
\[
 \eta_L:L\into M,\qquad
       \eta_L(z)(T)\ \Longleftrightarrow\ z\in T
\]
is an equivariant mono, as can be seen by testing singleton subsets.
Use $t=\eta_L r$ for the marker and $\ell=\eta_L s$ for the labels of
the elements of the fibers. Let $S:Y\to\Pow M$ classify the subobject
$(p,\ell):X\into Y\times M$. Then
\begin{equation}\label{members}
      S(y)[f]=\{\ell(x)\mid x\in X(d),\ p(x)=y|f\}.
\end{equation}
There is no choice of local representatives in this equality, since the
pair $(p,\ell)$ is monic and identifies $X$ with the subobject.
If $t(y)|f$ is fixed, then $y|f$ is fixed by the monicity of
$\eta_L$ and reflection of stabilizers by $r$. By \eqref{SG}
and equivariance, every label in~\eqref{members} is then fixed. Thus the code
lands in $W$. Its membership pullback is the original family with the
given labels. This proves (U5) for every $G$.
Together with Corollary~\ref{nogeneric} it proves
Theorem~\ref{main}(1).

\subsection{Realigning the marked codes}

\begin{proof}[Completion of the proof of Theorem~\ref{criterionthm}]
Assume \eqref{fixedlaw}. Let $p:X\to Y$ be pointwise small.
A prescribed cartesian square from $p|A$ to $\rho$ on an invariant
$A\into Y$ specifies a marker $t_A:A\to M$ and fiberwise injective
labels $\ell_A:X|A\to M$. Use Lemma~\ref{extension} with the maps
$r,s$ of Lemma~\ref{markers} to extend $t_A$ along $A\into Y$
and $\ell_A$ along $X|A\into X$, respectively. The extensions
$t,\ell$ are equivariant by invariance of~\eqref{formula} under
isomorphisms. We can perform both constructions in the ordinary
sheaf topos, since forgetting the action preserves finite limits
and power objects. The labels remain injective on fibers. Form $S$
as in~\eqref{members}, which gives the size bound in~\eqref{valid}.

In $\A$ put $F=t^{-1}(M^G)$. For each $g\in G$ and $y\in F$,
equivariance gives $t(y)=t(gy)$. Invariance of $A$ makes the
boundary propositions for $y$ and $gy$ equivalent. By
Lemma~\ref{extension}, $y\in A$ or $r(y)=r(gy)$. The latter
equality defines precisely $E_g(Y)$, by Lemma~\ref{markers}.
Thus $F\leq A\vee E_g(Y)$ for every $g$. Now \eqref{fixedlaw} gives
\[
          F=(F\cap A)\vee(F\cap Y^G).
\]
Over $F\cap A$ the labels are fixed by validity of the old code.
Over $F\cap Y^G$ they are fixed by \eqref{SG} and equivariance.
Separatedness therefore makes the restriction of $\ell$ to
$X\times_Y F$ factor through $M^G$. This proves the fixedness
condition in~\eqref{valid} at every restriction. Hence $(t,S)$
lands in~$W$. On $A$ the marker is unchanged. Since the prescribed
square is cartesian, the mono $(p|A,\ell_A)$ represents exactly
the membership subobject of $A\times M$ specified by the old code.
Thus the restricted subset code equals the original one. The labels
also agree, so the top arrows agree as well. This proves (U8).
\end{proof}

\section{Finite generation and the topology of the site}\label{chains}

\subsection{Groups and tail sites}

\begin{thm}[All small sites]\label{all}
For $\calS_G$ with $|G|<\ka$, the following are equivalent.
\begin{enumerate}
\item The pointwise class admits a realigning generic on every
$\calS_G$-small internal site.
\item $G$ is finitely generated.
\end{enumerate}
\end{thm}
\begin{proof}
If $G$ has a finite generating set $F$, a section fixed by $F$ is
fixed by $G$, including after any restriction. Hence
\[
 \bigcap_{g\in G}(A\vee E_g(Y))
       \ \leq\ \bigcap_{g\in F}(A\vee E_g(Y))
       = A\vee \bigcap_{g\in F}E_g(Y)
       = A\vee Y^G .
\]
The middle equality is finite distributivity. An object of
$\GSet$ is $\calS_G$-small precisely when its action is trivial
and its cardinality is less than $\ka$. Thus every small internal
site has trivial action on both objects and arrows, hence on sieves
and covering sieves. Theorem~\ref{criterionthm} applies.

Conversely, suppose $G$ is not finitely generated. Let $\theta$ be
the least cardinality of a generating set, viewed as an initial ordinal.
It is an infinite limit ordinal less than $\ka$. Enumerate a generating
set as $(g_\alpha)_{\alpha<\theta}$. Then
$H_\alpha=\langle g_\xi\mid \xi<\alpha\rangle$ are proper subgroups
forming a nondecreasing chain with union $G$. Proposition~\ref{tail}
gives a small site witnessing failure.
\end{proof}

In particular, if $G$ is nontrivial and finitely generated, then
$\calS_G$ fails (U7) by Proposition~\ref{base}, yet realignment
lifts to every small site. Descent is therefore sufficient for the
general construction but unnecessary for some individual classes.

For a nonzero limit ordinal $\theta<\ka$, take the space
$\theta\cup\{\infty\}$ with basis the singletons $D_\alpha$ for
$\alpha<\theta$ and the tails $T_\alpha=\{\infty\}\cup[\alpha,\theta)$.
Every basic cover of $T_\alpha$ has a disjoint refinement consisting
of one tail $T_\beta$ and the singletons $D_\xi$ for
$\alpha\leq\xi<\beta$. Denote this basis site by $\C_\theta$.
It has fewer than~$\ka$ objects and arrows.

\begin{prop}[Tail sites]\label{tail}
The pointwise class on $\C_\theta$ admits a realigning generic exactly
when $G$ is not the union of a nondecreasing $\theta$-indexed chain of
proper subgroups.
\end{prop}
\begin{proof}
Given such a chain $(H_\alpha)$ exhausting $G$, take
\[
 Y(D_\alpha)=G/H_\alpha,\qquad
 Y(T_\alpha)=\prod_{\alpha\leq\xi<\theta}G/H_\xi .
\]
Use left translation and the evident projections. The product
decomposition for each disjoint refinement gives the sheaf condition.
Take $A(D_\alpha)=Y(D_\alpha)$ and $A(T_\alpha)=\varnothing$.
The section $y=(\e H_\xi)_{\xi<\theta}$ on $T_0$ is fixed by each
$g$ on some tail, so $y$ lies in every $A\vee E_g(Y)$. Every cover
of $T_0$ contains a tail. On a tail $T_\beta$, the coordinate
$\e H_\beta$ has proper stabilizer, and $A$ is empty there.
Hence $y$ does not lie in $A\vee Y^G$. This contradicts
\eqref{fixedlaw}.

For the converse take a section in the left side of
\eqref{fixedlaw}. On an isolated point it is either in $A$ or fixed
by all of $G$, since the only covering sieve is maximal. On $T_\alpha$
write the section as $y$. If $y$ belongs to $A$ on some tail,
that tail and the earlier singletons suffice. Otherwise each $g$
fixes $y$ on some tail, by the covering description. The subgroups
$\Stab_G(y|T_\beta)$ for $\beta\geq\alpha$ are nondecreasing and
exhaust $G$. Extend the chain to the earlier indices by repeating
$\Stab_G(y|T_\alpha)$. If $G$ is not a union of such a chain of
proper subgroups, some tail stabilizer is $G$. This tail and the
earlier singletons again give a cover witnessing membership in
$A\vee Y^G$. Theorem~\ref{criterionthm} now applies.
\end{proof}

\begin{cor}[Cumulative counterexample]\label{negativecum}
The failure in Section~\ref{negative} occurs at the bottom of a
cumulative hierarchy if a sequence of increasing strongly inaccessible
cardinals $\ka=\ka_0<\ka_1<\cdots$ is available externally.
\end{cor}
\begin{proof}
Use $\calS_G$ at level zero and at each positive level all maps with
fibers of cardinality less than $\ka_n$, allowing arbitrary stabilizer
actions. The orbit construction in Proposition~\ref{base} gives
cartesian inclusions of generic maps by including the lower indexing
data. There are at most $2^{|G|}$ subgroups. For each such subgroup
and each ordinal below $\ka_n$, fewer than $\ka_n$ actions are
possible by strong inaccessibility. Thus there are at most $\ka_n$
summands, each of size less than $\ka_n$. Both objects of the generic
map are therefore small at the next level. Complements give (U8)
at every level. As in Section~\ref{transfer}, this allows compatible
choices of codes for dependent sums and products, using external
choice for the sequence. A lift of this prescribed hierarchy to the
site of Section~\ref{negative} would lift its bottom level,
contradicting Corollary~\ref{nogeneric}.
\end{proof}

\subsection{Countable groups and countable intersections}

For a countably generated group that is not finitely generated, the
fixed point criterion can be expressed in the subobject lattices of
the ordinary sheaf topos~$\A$. The key is to realize a decreasing
sequence of subobjects as fixed point conditions on a coset object.

\begin{prop}[Joins and countable meets]\label{countable}
Let $G$ be countably generated and not finitely generated. The pointwise
class in $\A^G$ has a realigning generic if and only if
\begin{equation}\label{law}
        a\vee\bigcap_{n\in\N} b_n
             =\bigcap_{n\in\N}(a\vee b_n)
\end{equation}
for all $B\in\A$ and all $a,b_n\in\Sub_\A(B)$.
\end{prop}
\begin{proof}
Since $G$ is countable, \eqref{law} implies \eqref{fixedlaw}.
For the other direction take a nondecreasing sequence of proper
subgroups $H_0\subseteq H_1\subseteq\cdots$ with $H_0=\{\e\}$
and union $G$, using successively the first finitely many generators.
Write $m(g)$ for the first index at which $g$ enters and set
\[
            d_n=\bigcap_{i<n} b_i,\qquad k_g=d_{m(g)} .
\]
Here $d_0=B$. Under $B\times\Delta G\cong\coprod_{g\in G}B$,
the family $(k_g)$ defines a subgroup object
$K=\coprod_{g\in G}k_g$ of $B\times\Delta G$ in $\A/B$.
Indeed $k_\e=B$ and $k_{g^{-1}}=k_g$, while
$m(gh)\leq\max(m(g),m(h))$ gives $k_g\cap k_h\leq k_{gh}$.

Form the left coset object $Y=(B\times\Delta G)/K$ in the slice.
On the summands indexed by $h,h'\in G$ its defining relation is
\[
       (b,h)\sim(b,h')\quad\Longleftrightarrow\quad
                         b\in k_{h^{-1}h'} .
\]
This relation is invariant under left translation, so $Y$ carries
a left $G$-action over $B$. Let $A$ be the inverse image of~$a$.
Pull \eqref{fixedlaw} back along the identity coset section
$B\to Y$ in $\A$. By effectiveness of the relation, the inverse
image of $E_g(Y)$ is exactly $k_g$. Since pullback preserves
intersections and finite joins, we obtain
\[
       \bigcap_{g\in G}(a\vee k_g)=a\vee\bigcap_{g\in G}k_g.
\]
The indices $m(g)$ are unbounded because each $H_n$ is proper.
Thus $\bigcap_g k_g=\bigcap_n b_n$. Applying finite distributivity
to each $a\vee d_{m(g)}$ gives
$\bigcap_g(a\vee k_g)=\bigcap_n(a\vee b_n)$, proving~\eqref{law}.
\end{proof}

\begin{cor}[$P$-spaces]\label{pspace}
Let $G$ be countably generated but not finitely generated, and let
$X$ be a $T_1$ space with a basis of size less than~$\ka$.
The pointwise class for $G$-sheaves on this basis admits a realigning
generic if and only if $X$ is a $P$-space, meaning that countable
intersections of open sets are open. For metrizable $X$ this is
equivalent to discreteness.
\end{cor}
\begin{proof}
By Proposition~\ref{countable} it suffices to characterize
\eqref{law}. Assume first that it holds, and take open sets $b_n$
containing a point~$x$.
On the terminal sheaf put $a=X\setminus\{x\}$, open by the $T_1$
hypothesis. Each join $a\vee b_n$ equals $X$. Since a meet of opens
is the interior of their intersection, \eqref{law} gives
$x\in\operatorname{int}(\bigcap_n b_n)$. This holds for every point
in the intersection.

Conversely, on each open subspace of a $P$-space, countable meets of
opens are set-theoretic intersections. The ordinary distributive law
therefore gives~\eqref{law} for subobjects of open stages. Pullback
along sections from these stages preserves both sides and detects
equality of subobjects of any sheaf. Finally, in a metric space
$\{x\}=\bigcap_{n\geq 1}B(x,1/n)$, and every discrete space is a
$P$-space.
\end{proof}


\newpage
\begin{thebibliography}{GSS26}
\raggedright
\setlength{\itemsep}{5pt}

\bibitem[Ber11]{vdB}
B.~van den Berg.
\href{https://staff.fnwi.uva.nl/b.vandenberg3/Habil/habil.pdf}{\emph{Categorical semantics of constructive set theory}}.
Habilitationsschrift, Technische Universit\"at Darmstadt, 2011.

\bibitem[BM12]{vdBM}
B.~van den Berg and I.~Moerdijk.
``Aspects of predicative algebraic set theory III: Sheaves''.
In: \emph{Proceedings of the London Mathematical Society} (3) 105.5
(2012), pp.~1076--1122.
\textsc{doi}: \href{https://doi.org/10.1112/plms/pdr066}{10.1112/plms/pdr066}.

\bibitem[GSS26]{GSS}
D.~Gratzer, M.~Shulman and J.~Sterling.
``Strict universes for Grothendieck topoi''.
In: \href{https://tac.mta.ca/tac/volumes/45/30/45-30abs.html}{\emph{Theory and Applications of Categories}}
45 (2026), no.~30, pp.~1227--1279.
arXiv: \href{https://arxiv.org/abs/2202.12012v3}{2202.12012v3}.

\bibitem[HS97]{HS}
M.~Hofmann and T.~Streicher.
\href{https://www2.mathematik.tu-darmstadt.de/~streicher/NOTES/lift.pdf}{\emph{Lifting Grothendieck universes}}.
Unpublished note, 1997.

\bibitem[Str05]{Str}
T.~Streicher.
``Universes in toposes''.
In: \emph{From Sets and Types to Topology and Analysis}.
Ed.\ by L.~Crosilla and P.~Schuster.
Oxford Logic Guides~48. Oxford University Press, 2005, pp.~78--90.
\textsc{doi}: \href{https://doi.org/10.1093/acprof:oso/9780198566519.003.0005}{10.1093/acprof:oso/9780198566519.003.0005}.
\end{thebibliography}
\end{document}